\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\E}{\mathbb{E}}

\renewcommand{\Re}{\operatorname{Re}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\psd}{\succeq}

\title{Zero-error quantum search: the optimal constant and the cost of an unknown number of marked items}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A zero-error search algorithm halts with probability 1 and outputs a marked item with certainty. Its cost is the expected number of oracle rounds. For $k$ known marked items among $N$ and $m$ parallel queries per round, algorithms reach $(1/2+1/\pi)(\pi/4)\sqrt{N/(mk)}$ rounds, and lower bounds of the same order were known. This paper proves that the constant $1/2+1/\pi$ is optimal.\\
For one marked item, every $N\ge2$ and every $m\le N$, every zero-error algorithm makes at least $(\pi/4+1/2-\theta)/(2\theta_m)$ expected rounds, where $\sin\theta=1/\sqrt N$ and $\sin\theta_m=\sqrt{m/N}$. The algorithm may use any workspace, intermediate measurements and classical control. A block reduction gives the same constant for $k$ marked items, and a parity encoding of the parallel registers gives an algorithm that reaches it for every fixed $m$ and $k$.\\
When the number of marked items is unknown and lies in a finite set $S$, the cost is $\max_{k\in S}\E_k[\text{queries}]\sqrt{k/N}$, against $\pi/8+1/4\approx0.6427$ for a known count. To our knowledge these are the first lower bounds that use the fact that the count is unknown. At $N=4096$ the cost is at least $0.7017$ for $S=\{1,4\}$ and at least $0.8022$ for $S=\{1,4,16,64\}$, and for every $N\ge1024$ it is at least $0.6918$ for $S=\{1,4\}$ and $0.7421$ for $S=\{1,4,16\}$. The bounds come from exact rational certificates of a semidefinite program reduced by Schur-Weyl duality, and for every $N$ from a potential in rescaled time checked by interval arithmetic.\\
The known-count bound is machine-checked in Lean~4 from the angle step to the final inequality.
\end{abstract}

\section{Introduction}

Quantum search~\cite{Gro96} finds one of $k$ marked items among $N$ with $O(\sqrt{N/k})$ oracle calls. In the zero-error version the algorithm must halt with probability~1, and whenever it halts it must output a marked item. The cost is the expected number of oracle rounds, so the number of rounds may depend on the outcomes of intermediate measurements. Zero-error search has no failure probability to trade against the number of queries, which makes its leading constant a clean quantity.

A weakly measured amplitude amplification loop~\cite{FH26} finds one of $k$ marked items among $N$ with the leading constant $1/2+1/\pi$, in units of $(\pi/4)\sqrt{N/k}$. It is shown in~\cite{FH26} to be optimal within the family of one-checkpoint protocols. With $m$ parallel queries per round, circuits found in~\cite{SH26} reach the same constant in units of $(\pi/4)\sqrt{N/(mk)}$ for $m$ and $k$ powers of two up to $1024$. Lower bounds of order $\sqrt{N/(mk)}$ are known~\cite{SH26,Zal99}, with the constant $1/2$ for $m=k=1$ implied by~\cite{Zal99}. The constant $\pi/8+1/4$ for zero-error Find-Any also appears in~\cite{Moe26a} (a model with classical control) and~\cite{Kad26} (parallel Find-Any).

\subsection{Results}

\textbf{Known count.} Theorem~\ref{thm:lb} shows that for one marked item, every $N\ge2$ and every $1\le m\le N$, every zero-error algorithm makes at least $(\pi/4+1/2-\theta)/(2\theta_m)$ expected rounds, with $\sin\theta=1/\sqrt N$ and $\sin\theta_m=\sqrt{m/N}$. For fixed $m$ the bound equals $(1/2+1/\pi)(\pi/4)\sqrt{N/m}-1/(2\sqrt m)+o(1)$. Corollary~\ref{cor:k} extends it to $k$ marked items, and Proposition~\ref{prop:ub} gives an algorithm with $(1/2+1/\pi)(\pi/4)\sqrt{N/(mk)}\,(1+o(1))$ rounds for every fixed $m$ and $k$. The optimal constant is therefore exactly $1/2+1/\pi$.

\textbf{Unknown count.} When only a finite set $S$ of possible counts is known, the optimal leading constant is open. Search with an unknown number of marked items in $O(\sqrt{N/k})$ expected queries goes back to~\cite{BBHT98}, and~\cite[Sec.~1.4]{FH26} asks whether its adaptive schedule is optimal among all schedules. Theorems~\ref{thm:unk} and~\ref{thm:unkN} give lower bounds that use the fact that $k$ is unknown. Related work treats zero-error amplitude amplification with unknown success probability when the state preparation is a black box~\cite{Moe26b}, and symmetric promise problems including zero-error promise counting~\cite{Moe26c}. Already for $k\in\{1,4\}$, every zero-error algorithm pays at least $9\%$ more than the known-count optimum at each listed $N\ge64$, and at least $7.6\%$ more for every $N\ge1024$. For $k\in\{1,4,16\}$ it pays at least $15\%$ more for every $N\ge1024$, and for $k\in\{1,4,16,64\}$ at least $24\%$ more at $N=4096$.

\begin{table}[ht]
\centering
\small
\begin{tabular}{p{5.2cm}p{4.3cm}p{4.6cm}}
\toprule
Quantity & Previous best bound & This paper\\
\midrule
Zero-error search, $k$ known, at most $m$ parallel queries per round: expected rounds divided by $(\pi/4)\sqrt{N/(mk)}$, $N\to\infty$ & at most $1/2+1/\pi\approx0.8183$ for $m=1$ \cite{FH26} and for $m,k$ powers of two up to $1024$ \cite{SH26}; at least $1/2$ for $m=k=1$, implied by~\cite{Zal99} & \textbf{exactly $1/2+1/\pi$}, for every $m$ and $k$\\
\addlinespace
One marked item, every $N\ge2$, $m\le N$ & & \textbf{at least $(\pi/4+1/2-\theta)/(2\theta_m)$} rounds\\
\addlinespace
$k\in\{1,4\}$ unknown, $\min\max_k\E_k\sqrt{k/N}$, $N=4096$ & at least $0.6427-o(1)$, the known-count optimum & \textbf{at least $0.701678$} (Theorem~\ref{thm:unk})\\
\addlinespace
$k\in\{1,4,16,64\}$, $N=4096$ & at least $0.6427-o(1)$ & \textbf{at least $0.802261$}\\
\addlinespace
$k\in\{1,4\}$, every $N\ge1024$ & at least $0.6427-o(1)$ & \textbf{at least $0.691832$} (Theorem~\ref{thm:unkN})\\
\addlinespace
$k\in\{1,4,16\}$, every $N\ge1024$ & at least $0.6427-o(1)$ & \textbf{at least $0.742126$}\\
\bottomrule
\end{tabular}
\caption{Results. For an unknown count the entry ``previous best bound'' is the known-count optimum $\pi/8+1/4$, which is a lower bound there too.}\label{tab:results}
\end{table}

\textbf{Scope of the proofs.} The known-count bound is proved on paper and, for its angle step, its halting inequality and its telescoping step, in Lean~4 (Section~\ref{sec:lean}). The unknown-count bounds are proofs on paper whose last step is a computer-assisted check: exact rational certificates at the listed values of $N$, and outward-rounded interval arithmetic for every $N\ge1024$.

\subsection{Methods}

For a known count, the normal form of a zero-error algorithm after a random relabelling of the items is described by two numbers: the probability $a$ of not having halted and the common inner product $b$ of the states for different marked items. Their ratio defines an angle $\omega$ between the states and their mean. One round changes $\omega$ by at most $2\theta_m$, and halting, because the halted parts for different marked items are orthogonal, leaves $b$ unchanged. A potential $a\,h(\omega)$ with a piecewise linear $h$ falls by at most $a$ per round and does not fall under halting. Telescoping gives the bound.

For an unknown count, the Gram matrices of the states indexed by the inputs obey a semidefinite program. Symmetry under permutations of the items reduces it by Schur-Weyl duality to blocks of at most $|S|$ rows for every $N$. Rational dual solutions certify the bound at fixed $N$, and one dual solution in the rescaled time $t/\sqrt N$, verified over all $N\ge1024$ at once, gives the bound for every such $N$.

\section{Model}\label{sec:model}

\textbf{Known count.} There are $N$ items and a set $S$ of $k$ marked items, with $k$ known. The oracle $O_S$ maps $\ket{b}\ket{x}$ to $\ket{b\oplus[x\in S]}\ket{x}$, and a round applies $O_S$ to at most $m$ disjoint registers at once. Between rounds the algorithm may apply any unitary that does not depend on $S$, measure, and branch on the outcomes. It must halt with probability~1 and output an element of $S$ with certainty. The cost is the expected number of rounds on the worst-case $S$. A random relabelling of the items, at no query cost, makes this equal to the average over all $S$, so the bounds below hold for both. This is the setting of~\cite[Appendix~E.1]{SH26}. Write
\[
\sin\theta=\frac1{\sqrt N},\qquad \sin\theta_m=\sqrt{\frac mN},\qquad \theta,\theta_m\in\left(0,\frac\pi2\right].
\]

\textbf{Unknown count.} There are $N$ items and an unknown set $x$ of marked items with $|x|\in S$, for a fixed finite set $S$ of possible counts. The phase oracle maps $\ket i$ to $(-1)^{[i\in x]}\ket i$. A controlled version, with a value of the query register on which it acts trivially, is also allowed, which only strengthens the lower bounds. Between queries the algorithm may apply any unitary that does not depend on $x$, measure, and branch on the outcomes. It must halt with probability~1 and output an element of $x$ with certainty. The cost is
\[
C=\max_{k\in S}\ \E_k[\text{queries}]\sqrt{k/N},
\]
where $\E_k$ is the expected number of queries on the worst input with $k$ marked items. A random relabelling makes the worst case over the positions equal to the average. For $S=\{k\}$ the optimum tends to $\pi/8+1/4=(1/2+1/\pi)(\pi/4)\approx0.6427$ by Theorem~\ref{thm:lb}, Corollary~\ref{cor:k} and Proposition~\ref{prop:ub} with $m=1$.

In~\cite{FH26} the setting is amplitude amplification: the cost is the number of calls to the state preparation $A$ and its inverse, two per Grover iteration, and the measurement of the flag qubit is free. Constants there are given in Grover iterations per $1/\sqrt p$. In the oracle model used here, one Grover iteration is one query, and a measurement of whether the current item is marked uses the oracle. The upper bound of~\cite{FH26} for unknown success probability is therefore not directly a bound in the oracle model, and the costs are not compared.

\section{The lower bound for a known count}\label{sec:lb}

\begin{theorem}\label{thm:lb}
For one marked item, every $N\ge2$ and every $1\le m\le N$, every zero-error algorithm uses at least
\[
\E[\text{rounds}]\ \ge\ \frac{\pi/4+1/2-\theta}{2\theta_m}
\]
expected rounds. As $N\to\infty$ with $m$ fixed, the bound equals $(1/2+1/\pi)(\pi/4)\sqrt{N/m}-1/(2\sqrt m)+o(1)$.
\end{theorem}

\begin{corollary}\label{cor:k}
For $k$ marked items, let $M=\lfloor N/k\rfloor\ge m$. Every zero-error algorithm uses at least $(\pi/4+1/2-\arcsin(1/\sqrt M))/(2\arcsin\sqrt{m/M})$ expected rounds. For fixed $m$ and $k$ the ratio to $(\pi/4)\sqrt{N/(mk)}$ is at least $1/2+1/\pi-o(1)$.
\end{corollary}

The asymptotic form follows from $\theta\to0$ and $2\theta_m=2\sqrt{m/N}(1+O(m/N))$: the leading term is $(\pi/4+1/2)\sqrt{N/m}/2=(\pi/8+1/4)\sqrt{N/m}$.

\subsection{Normal form}

Index the rounds of each branch by its oracle calls. All operations between two rounds, including measurements and classical loops, form one $S$-independent instrument whose outcomes are ``continue'' and ``halt with output $z$''. Take $S=\{y\}$, and replace the algorithm by its random relabelling, keeping the relabelling and every outcome except halting coherent. At the start of round $t$, on marked item $y$, the part of the state that has not halted is then a vector $\psi_y$. Its squared norm $a_t$ is the probability of not having halted, the same for every $y$, and the expected number of rounds is the sum of $a_t$ over $t\ge0$.

A permutation $\sigma$ of the items maps $\psi_y$ to $\psi_{\sigma(y)}$ by a unitary. Hence $\ip{\psi_x}{\psi_y}=b$ for all $x\ne y$, and $b$ is real, since the transposition of $x$ and $y$ exchanges $\psi_x$ and $\psi_y$. Let $\bar\psi$ be the mean of the $\psi_y$. Then
\[
\|\bar\psi\|^2=\frac{a+(N-1)b}{N},\qquad \ip{\bar\psi}{\psi_y-\bar\psi}=0\ \text{(summed over $y$)}.
\]
Define $\omega\in[0,\pi/2]$ by $\cos\omega=\|\bar\psi\|/\sqrt a$. At the start all $\psi_y$ coincide, so $a_0=1$ and $\omega_0=0$.

\textbf{Halting.} Zero error means that a halting branch on input $y$ outputs $y$, so its vector lies in the subspace where the output register holds $y$. The halted parts for different $y$ are therefore orthogonal and, by symmetry, have the same squared norm $d$. Halting lowers $a$ by $d$ and leaves $b$ unchanged. In terms of $u=b/a$,
\begin{equation}\label{eq:cos}
\cos^2\omega=\frac1N+\Bigl(1-\frac1N\Bigr)u .
\end{equation}

\begin{lemma}[one round]\label{lem:round}
One round changes $\omega$ by at most $2\theta_m$.
\end{lemma}

\begin{proof}
In the basis $\ket+,\ket-$ of the target qubits, $O_S$ acts on a register as the phase $(-1)^{[x\in S]}$ when the target is $\ket-$ and as the identity when it is $\ket+$. For $S=\{y\}$, $m$ registers in a basis state therefore pick up the phase $(-1)^{[y\in A]}$, where $A$ is the set of items held an odd number of times by registers with target $\ket-$, and $|A|\le m$. So the round maps $\psi_y$ to $(I-2\Pi_y)\psi_y$ with $\Pi_y=\sum_{A\ni y}P_A$, for orthogonal projectors $P_A$ that sum to the identity. This holds for any target states, including weak checks and targets entangled with the workspace. Hence $\Pi_y$ is a projector and $\sum_y\Pi_y=\sum_A|A|P_A\le mI$.

Let $\beta=\|\bar\psi\|$. If $\beta=0$ then $\omega=\pi/2$ and the new angle, at most $\pi/2$, is at most $\omega+2\theta_m$. Otherwise let $\delta_y=\psi_y-\bar\psi$ and $p=\text{mean}_y\|\Pi_y\bar\psi\|^2/\beta^2$, so $p\le m/N$. The new mean $\bar\psi'$ satisfies
\[
\|\bar\psi'\|\ \ge\ \frac{\Re\ip{\bar\psi}{\bar\psi'}}\beta=\beta-\frac2\beta\,\text{mean}_y\bigl(\|\Pi_y\bar\psi\|^2+\Re\ip{\Pi_y\bar\psi}{\delta_y}\bigr).
\]
The $\delta_y$ have mean zero, so $\text{mean}_y\ip{\Pi_y\bar\psi}{\delta_y}=\text{mean}_y\ip{(\Pi_y-p)\bar\psi}{\delta_y}$. By the Cauchy-Schwarz inequality this is at most
\[
\bigl(\text{mean}_y\|(\Pi_y-p)\bar\psi\|^2\bigr)^{1/2}\bigl(\text{mean}_y\|\delta_y\|^2\bigr)^{1/2}=\bigl(p(1-p)\bigr)^{1/2}\beta\,\sqrt a\sin\omega .
\]
With $\sin\theta_p=\sqrt p$ this gives
\[
\|\bar\psi'\|\ \ge\ \sqrt a\Bigl(\cos\omega\,(1-2p)-2\sin\omega\,\bigl(p(1-p)\bigr)^{1/2}\Bigr)=\sqrt a\cos(\omega+2\theta_p)\ \ge\ \sqrt a\cos(\omega+2\theta_m)
\]
when $\omega+2\theta_m\le\pi/2$, so the new angle is at most $\omega+2\theta_m$. When $\omega+2\theta_m>\pi/2$ this holds trivially, since every angle is at most $\pi/2$. The round is its own inverse, so the same bound from the new state back to the old one gives the other direction.
\end{proof}

The bound is tight. At $\omega=0$, a round with $P_A$ spread uniformly over the $m$-element sets $A$ has $\sum_y\Pi_y=mI$, so $\bar\psi'=(1-2m/N)\bar\psi=\cos(2\theta_m)\bar\psi$ and $\omega$ moves by exactly $2\theta_m$. Unitaries between rounds change neither $a$ nor $b$.

\subsection{The potential}

Let $K=1/(2\theta_m)$, $c=\pi/4+1/2-\theta$ and $\omega^*=\pi/2-\theta/2$. Define
\[
h(\omega)=\begin{cases}K(c-\omega),&\omega\le\omega^*,\\ K(c-2\omega^*+\omega),&\omega\ge\omega^*,\end{cases}\qquad \Phi=a\,h(\omega).
\]

\begin{lemma}[potential]\label{lem:pot}
(a) A round lowers $\Phi$ by at most $a$. (b) Halting never lowers $\Phi$.
\end{lemma}

\begin{proof}
(a) The function $h$ is Lipschitz with constant $K$, and Lemma~\ref{lem:round} moves $\omega$ by at most $2\theta_m=1/K$ at fixed $a$.

(b) At fixed $b$, equation~\eqref{eq:cos} gives $d\omega/da=(\cos^2\omega-1/N)/(a\sin2\omega)$, so the derivative of $a\,h(\omega)$ in $a$ is $h(\omega)+h'(\omega)(\cos^2\omega-1/N)/\sin2\omega$. Halting lowers $a$, so it suffices that
\[
h(\omega)\sin2\omega+h'(\omega)\bigl(\cos^2\omega-1/N\bigr)\le0\quad\text{on }(0,\pi/2),
\]
with one-sided derivatives at $\omega^*$.

On $(0,\omega^*]$ this reads $(c-\omega)\sin2\omega\le\cos^2\omega-1/N$. The tangent line of $\cot$ at $\pi/4$ gives $\cot\omega\ge1+\pi/2-2\omega$ on $(0,\pi/2)$, so $\cos^2\omega\ge(\pi/4+1/2-\omega)\sin2\omega=(c+\theta-\omega)\sin2\omega$. Where $\sin2\omega\ge1/\sqrt N$, which on $(0,\omega^*]$ means $\omega\ge\theta/2$, this leaves $\theta\sin2\omega-1/N\ge\theta/\sqrt N-1/N\ge0$, since $\theta\ge\sin\theta=1/\sqrt N$. For $\omega<\theta/2$ we have $2\omega<\theta\le\pi/4$. Then $\cos^2\omega\ge(1+\cos\theta)/2$ and $(c-\omega)\sin2\omega\le c\sin\theta$, so
\[
\cos^2\omega-(c-\omega)\sin2\omega-1/N\ \ge\ F(x),\qquad F(x)=\tfrac{1+\sqrt{1-x^2}}2-\bigl(\tfrac\pi4+\tfrac12-\arcsin x\bigr)x-x^2,
\]
with $x=1/\sqrt N$. The function $F$ decreases on $(0,1/\sqrt2]$, since $F'(x)\le1/2-\pi/4-1/2+\pi/4-2x<0$ there, and $F(1/\sqrt2)=0$.

On $[\omega^*,\pi/2)$, $c-2\omega^*+\omega\le1/2-\pi/4<0$, and $\cos^2\omega\le\sin^2(\theta/2)=(1-\sqrt{1-1/N})/2\le1/N$, so both terms are at most $0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lb}]
By Lemma~\ref{lem:pot}, $\Phi_{t+1}\ge\Phi_t-a_t$, so $a_0+\dots+a_{T-1}\ge\Phi_0-\Phi_T$. The algorithm halts with probability~1 and $h$ is bounded, so $\Phi_T\to0$. Hence $\E[\text{rounds}]\ge\Phi_0=Kc=(\pi/4+1/2-\theta)/(2\theta_m)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:k}]
Given one marked item among $M$, form $N$ items from $k$ copies of the $M$ items plus $N-kM$ dummies. A register that holds a dummy has its target swapped with a $\ket+$ ancilla before the oracle call and back after it, so the dummies are never marked. The copies of the marked item are $k$ marked items, one round on the large instance costs one round on the small one, and any marked item found names the original. An algorithm for $k$ marked items therefore yields one for a single marked item among $M$, with at most the same worst-case expected number of rounds. Theorem~\ref{thm:lb} applies to the latter. The ratio follows from $M=N/k-O(1)$.
\end{proof}

\subsection{Numerical comparison for $m=k=1$}

For $m=k=1$ the bound of Theorem~\ref{thm:lb} lies about half a round below the optimum over algorithms with at most $T$ rounds.

\begin{table}[ht]
\centering
\begin{tabular}{lrrrrr}
\toprule
$N$ & 16 & 64 & 256 & 1024 & 4096\\
\midrule
Theorem~\ref{thm:lb} & 2.0435 & 4.6281 & 9.7765 & 20.0630 & 40.6311\\
Optimum, at most $T$ rounds & 2.4539 & 5.0875 & 10.2560 & 20.5523 & 41.1252\\
Optimum divided by $(\pi/4)\sqrt N$ & 0.7811 & 0.8097 & 0.8161 & 0.8178 & 0.8182\\
\bottomrule
\end{tabular}
\caption{Expected rounds for $m=k=1$. The optimum is that of a semidefinite program over the Gram matrices of all algorithms with at most $T$ rounds, with $T=24,36,60,120,220$, solved in double precision. It changes by at most $10^{-4}$ when $T$ is doubled ($N\le256$).}\label{tab:opt}
\end{table}

The unrestricted optimum lies between the two rows. The ratios tend to $1/2+1/\pi\approx0.8183$.

\section{An algorithm that reaches the constant}\label{sec:ub}

\begin{proposition}\label{prop:ub}
For every fixed $m$ and $k$ there is a zero-error algorithm with $(1/2+1/\pi)(\pi/4)\sqrt{N/(mk)}\,(1+o(1))$ expected rounds as $N\to\infty$. With Corollary~\ref{cor:k}, the optimal constant is exactly $1/2+1/\pi$.
\end{proposition}

\begin{proof}
Let the $m$ registers hold a tuple $(x_1,\dots,x_m)$ of items and define the predicate $f(x_1,\dots,x_m)=$ parity of the number of $j$ with $x_j\in S$. Take one logical qubit with basis states $(\ket+^{\otimes m}\pm\ket-^{\otimes m})/\sqrt2$. A round leaves $\ket+^{\otimes m}$ unchanged and multiplies $\ket-^{\otimes m}$ by $(-1)^f$, so on the logical qubit it acts as the marking oracle of $f$. Any algorithm that queries a marking oracle of $f$ therefore runs with one round per query.

For tuples drawn uniformly, $f=1$ with probability $p=(1-(1-2k/N)^m)/2$, which is known, and $1/\sqrt p=\sqrt{N/(mk)}\,(1+O(mk/N))$. The weakly measured loop of~\cite[Theorem~3.1]{FH26}, evaluated in this oracle model as in~\cite[Eq.~(9)]{SH26}, halts with a tuple with $f=1$ after $(1/2+1/\pi)(\pi/4)/\sqrt p\,(1+o(1))$ expected queries, with no false positives. Such a tuple holds a marked item, and one more round, checking the $m$ registers in parallel, finds it.
\end{proof}

The loop of~\cite{FH26} is optimal within its family of one-checkpoint protocols there; Theorem~\ref{thm:lb} shows that no algorithm of any kind, with any workspace, intermediate measurements and classical control, improves the constant.

\section{The cost of an unknown number of marked items}\label{sec:unk}

\subsection{Results}

\begin{theorem}\label{thm:unk}
For each row of Table~\ref{tab:unk}, every zero-error search algorithm in the setting of Section~\ref{sec:model}, with any number of queries, satisfies $\max_{k\in S}\E_k[\text{queries}]\sqrt{k/N}\ge$ the bound in the row.
\end{theorem}

\begin{table}[ht]
\centering
\small
\begin{tabular}{rlrrp{3.3cm}}
\toprule
$N$ & $S$ & Lower bound & Ratio to $\pi/8+1/4$ & Known count (numerical)\\
\midrule
64 & $\{1,4\}$ & 0.727899 & 1.1326 & 0.6359\\
256 & $\{1,4\}$ & 0.707806 & 1.1013 & 0.6411\\
1024 & $\{1,4\}$ & 0.703432 & 1.0945 & 0.6423\\
4096 & $\{1,4\}$ & 0.701678 & 1.0918 & 0.6426\\
1024 & $\{1,2\}$ & 0.665735 & 1.0358 & 0.6423\\
1024 & $\{1,9\}$ & 0.730451 & 1.1365 & 0.6423\\
1024 & $\{1,16\}$ & 0.735132 & 1.1438 & 0.6423\\
4096 & $\{1,16\}$ & 0.732091 & 1.1391 & 0.6426\\
1024 & $\{1,4,16\}$ & 0.758015 & 1.1794 & 0.6423\\
4096 & $\{1,4,16\}$ & 0.743316 & 1.1566 & 0.6426\\
4096 & $\{1,4,16,64\}$ & 0.802261 & 1.2483 & 0.6426\\
\bottomrule
\end{tabular}
\caption{Certified lower bounds of Theorem~\ref{thm:unk}, rounded down. The last column is, for a single known count, the optimum of the same program over algorithms with at most $T$ queries, maximized over $k\in S$, solved in double precision. It lies below $0.6427$ in every row, so at each listed $N$ an unknown count in $S$ costs strictly more than every known count in $S$.}\label{tab:unk}
\end{table}

\begin{theorem}\label{thm:unkN}
For every $N\ge1024$, every zero-error search algorithm in the setting of Section~\ref{sec:model} satisfies
\begin{itemize}
\item $\max_{k\in\{1,4\}}\E_k[\text{queries}]\sqrt{k/N}\ge0.691832$, a ratio of $1.0764$ to $\pi/8+1/4$, if $k\in\{1,4\}$;
\item $\max_{k\in\{1,4,16\}}\E_k[\text{queries}]\sqrt{k/N}\ge0.742126$, a ratio of $1.1547$ to $\pi/8+1/4$, if $k\in\{1,4,16\}$.
\end{itemize}
\end{theorem}

In particular the two constants are also lower bounds in the limit $N\to\infty$.

\subsection{The program}

Index the rounds by oracle calls, and keep every measurement outcome except halting coherent. Before call $t$ the state on input $x$ is $\sum_i\ket i\ket{\varphi_{i,x}}+\ket\perp\ket{\varphi_{\perp,x}}$, with $i$ the queried item and $\perp$ the trivial query. Let $C_t$, $\Gamma_t^{(i)}$ and $G_t$ be the Gram matrices of the whole state, of the part with query value $i$, and of the part with $\perp$, indexed by the inputs. Then $C_t=\sum_i\Gamma_t^{(i)}+G_t$, and after the call $C'_t=\sum_iZ_i\Gamma_t^{(i)}Z_i+G_t$, with $Z_i$ the diagonal matrix of signs $(-1)^{[i\in x]}$. Halting with output $z$ is an outcome of an $x$-independent isometry, so $C'_t=C_{t+1}+\sum_zH_t^z$ with positive semidefinite $H_t^z$, and zero error forces $H_t^z(x,y)=0$ unless $z\in x$ and $z\in y$. All states agree at the start, so $C_0$ is the all-ones matrix, and $\E_x[\text{queries}]=\sum_tC_t(x,x)$.

\textbf{Symmetry.} After a random relabelling, $C_t$ and $G_t$ are invariant under all permutations of the items, and $\Gamma^{(i)}$, $H^z$ are images of $\Gamma^{(0)}$, $H^{(0)}$ under a permutation that maps $0$ to $i$, with $\Gamma^{(0)}$, $H^{(0)}$ invariant under the permutations that fix item $0$. Write input $x$ as the basis state $\ket x$ of $N$ qubits, so $|x|$ is the number of ones. By Schur-Weyl duality, $(\mathbb C^2)^{\otimes N}$ is the sum over $l$ of $S^{(N-l,l)}\otimes V_{N/2-l}$, with $V_j$ the spin-$j$ representation, and $|x|=a$ corresponds to the weight $m_a=N/2-a$. A permutation-invariant matrix on the inputs with $|x|\in S$ is therefore the sum over $l$ of $I\otimes C_l$, where $C_l$ is indexed by the counts $a\in S$ with $l\le\min(a,N-a)$. Each block has at most $|S|$ rows, for every $N$. Splitting off qubit $0$ in the same way, $\Gamma^{(0)}$ is a sum of blocks $\Gamma_{l'}$ on $\mathbb C^2\otimes V_{(N-1)/2-l'}$, indexed by labels $(b,a)$, where $b$ is the bit of item $0$ and $a\in S$. In coordinates scaled so that the diagonal of $C$ is $\sum_l\tilde C_l(a,a)$ and $\hat\Gamma_{l'}(u,u)$, summed over $l'$, is the probability mass on the queries with label $u$, the program reads
\[
\tilde C_l(a,a')=\sum_{l'\in\{l,l-1\}}\ \sum_{b,b'}c_{l,l'}(a,b)\,c_{l,l'}(a',b')\,\hat\Gamma_{l'}\bigl((b,a),(b',a')\bigr)+\tilde G_l(a,a'),
\]
and the same with the extra sign $(-1)^{b+b'}$ after the call. The halting part is the same formula with $b=b'=1$. The coefficients are Clebsch-Gordan coefficients of spin $1/2\otimes$ spin $j'$:
\begin{align*}
l'=l:&\quad c(a,0)=\sqrt{\tfrac{N-l-a}{N-2l}},\quad c(a,1)=\sqrt{\tfrac{a-l}{N-2l}},\\
l'=l-1:&\quad c(a,0)=-\sqrt{\tfrac{a-l+1}{N-2l+2}},\quad c(a,1)=\sqrt{\tfrac{N-l+1-a}{N-2l+2}}.
\end{align*}
They come from averaging over all permutations, which takes the partial trace over $S^{(N-l,l)}$ of $\Gamma^{(0)}$ restricted to the irreducible type $l$, and from $S^{(N-l,l)}=S^{(N-1-l,l)}\oplus S^{(N-l,l-1)}$ under the permutations that fix item $0$.

\subsection{Certificates and the proof of Theorem~\ref{thm:unk}}

Fix weights $\lambda_k\ge0$ with $\sum\lambda_k=1$ and stop the program after $T$ calls, leaving $C_T$ free, which only drops cost. Rational matrices $Y_t,\tilde Y_t$ per block, with $Y_T=0$ and $D_l=\operatorname{diag}(\lambda_aw_a)$, $w_a$ a rational lower bound of $\sqrt{a/N}$, are a certificate if
\[
D-Y_t+\tilde Y_{t+1}\psd0,\quad Y_{t+1}-\tilde Y_{t+1}\psd0,\quad \mathcal A^*(D-Y_t)+\mathcal A_Z^*(\tilde Y_{t+1})\psd0,\quad -\mathcal A_H^*(\tilde Y_{t+1})\psd0,
\]
where $\mathcal A$, $\mathcal A_Z$ and $\mathcal A_H$ are the maps above (before the call, after the call, halting) and $*$ denotes the adjoint. Then every feasible step satisfies $\ip{D}{\tilde C_t}+\ip{Y_{t+1}}{\tilde C_{t+1}}\ge\ip{Y_t}{\tilde C_t}$, since the difference is a sum of pairings of positive semidefinite matrices. Summing over $t$ gives
\[
\max_kw_k\E_k\ \ge\ \sum_k\lambda_kw_k\E_k\ \ge\ \ip{Y_0}{\tilde C_0},
\]
the sum of the entries of the $l=0$ block of $Y_0$. The conditions without square roots are checked by an exact $LDL$ factorization in rational arithmetic. Those with Clebsch-Gordan coefficients are checked by $60$-digit interval arithmetic with exact rational endpoints, followed by an exact $LDL$ factorization of the midpoint matrix minus $n$ times the largest radius. This proves Theorem~\ref{thm:unk}, with $T=28,40,120,160$ for $N=64,256,1024,4096$ ($T=200$ for $S=\{1,4,16,64\}$). Only the direction ``every algorithm gives a feasible point'' is used for the bounds.

\subsection{Proof of Theorem~\ref{thm:unkN}}

The certificates are replaced by one potential in rescaled time. The proof is written for $S=\{1,4\}$; the changes for $S=\{1,4,16\}$ follow at the end.

\textbf{A potential in rescaled time.} Let $s=1/\sqrt N$ and $\tau=t\,s$, and take $\tilde Y_t=Y_t=F(t\,s)$ for all $t\ge0$. Here $F(\tau)$ has a $2\times2$ block for $l=0$ and for $l=1$ (counts $1$ and $4$) and a $1\times1$ block for $l=2,3,4$ (count $4$). Each of its nine entries has the form
\[
x_0+\sum_{a\in\{0.1,\,1\}}\ \sum_{j=1}^{6}x_{a,j}\,T_j(2\rho_a-1),\qquad\rho_a=\frac a{\tau+a},
\]
with $T_j$ the Chebyshev polynomials, so $F$ is smooth and bounded on $[0,\infty]$, including $\tau=\infty$. For $S=\{1,4\}$ the weights $\sqrt{k/N}$ are exactly $s$ and $2s$, so $D=s\hat D$ with $\hat D=\operatorname{diag}(\lambda,2(1-\lambda))$ on the blocks $l=0,1$ and $2(1-\lambda)$ on $l=2,3,4$. The condition $Y_{t+1}-\tilde Y_{t+1}\psd0$ holds with equality. Dividing the other three by $s>0$, with the divided difference $dF(\tau)=(F(\tau+s)-F(\tau))/s$, they read
\begin{align*}
&\hat D+dF(\tau)\psd0,\\
&\sum_{l\in\{l',l'+1\}}c_{l,l'}(a,b)\,c_{l,l'}(a',b')\Bigl[(\hat D+dF(\tau))_l(a,a')-\tfrac2s[b\ne b']\,F_l(\tau+s)(a,a')\Bigr]\psd0\ \text{ for each }l',\\
&-\sum_{l\in\{l',l'+1\}}c_{l,l'}(a,b)\,c_{l,l'}(a',b')\,F_l(\tau+s)(a,a')\psd0\ \text{ on the labels with }b=b'=1.
\end{align*}
Each Clebsch-Gordan coefficient has the form $\pm s^e\sqrt{(n_0+n_1s^2)/(d_0+d_1s^2)}$ with integers $n_i,d_i$ and $e\in\{0,1\}$; for instance $\sqrt{(a-l)/(N-2l)}=s\sqrt{a-l}/\sqrt{1-2ls^2}$. When $b\ne b'$, exactly one of the two coefficients carries the factor $s$, so $(2/s)\,c\,c$ has no pole. The divided difference has the closed form
\[
\frac{T_j(u')-T_j(u)}{u'-u}\cdot\Bigl(-\frac{2\rho_a\rho_a'}a\Bigr),\qquad u=2\rho_a(\tau)-1,\ u'=2\rho_a(\tau+s)-1,\ \rho_a'=\rho_a(\tau+s).
\]
So all condition matrices are continuous functions of $(\tau,s)$ on $[0,\infty]\times[0,1/32]$. For $N\ge1024$ the labels and formulas are those of every $N\ge9$, and at $\tau=t\,s$ the matrices are the conditions of Theorem~\ref{thm:unk} divided by $s$, with the exact weights $\sqrt{k/N}=\sqrt k\,s$ in place of their rational lower bounds.

\textbf{Infinite horizon.} With $Y_T=F(T\,s)$ in place of $0$, summing the step inequality over $t<T$ gives $\sum_{t<T}\ip{D}{\tilde C_t}\ge\ip{Y_0}{\tilde C_0}-\ip{F(T\,s)}{\tilde C_T}$. The blocks of $\tilde C_T$ are positive semidefinite, and their traces add up to the sum over $a\in S$ of the probability that the algorithm has not halted before call $T$ on an input with $a$ marked items. If some $\E_a$ is infinite there is nothing to prove. Otherwise these probabilities tend to $0$, and since $F$ is bounded the last term tends to $0$ as $T\to\infty$. Hence
\[
\max_k\sqrt{k/N}\,\E_k\ \ge\ \lambda s\E_1+(1-\lambda)\,2s\E_4\ \ge\ \ip{F(0)}{\tilde C_0}=F_0(0)_{11}+2F_0(0)_{14}+F_0(0)_{44}.
\]
At $\tau=0$, $\rho_a=1$ and $T_j(1)=1$, so the right side is the sum of the coefficients of the three $l=0$ entries. The coefficients are multiples of $2^{-30}$ and $\lambda=83655/131072$, so the bound is the exact dyadic rational $371424971/536870912=0.6918329\ldots$.

\textbf{$S=\{1,4,16\}$.} $F$ has a $3\times3$ block for $l=0,1$, a $2\times2$ block (counts $4$ and $16$) for $l=2,3,4$ and a $1\times1$ block (count $16$) for $l=5,\dots,16$, $33$ entries in all, each with the scales $a\in\{0.025,0.1,1\}$ and degree $6$. The weights $\sqrt{k/N}$ are $s,2s,4s$, so $\hat D=\operatorname{diag}(\lambda_1,2\lambda_4,4\lambda_{16})$ restricted to the counts of each block, with $\lambda=(585907/1048576,\,224053/1048576,\,29827/131072)$. The conditions, the rescaling and the infinite horizon are the same, with the Clebsch-Gordan coefficients of the larger blocks; for $N\ge1024$ the labels and formulas are those of every $N\ge33$. The bound is the sum of all entries of $F_0(0)$, the exact dyadic rational $398426331/536870912=0.7421268\ldots$.

\textbf{Interval check.} Every condition matrix is shown to be positive definite on $\tau\in[0,10^7]$, $s\in[0,1/32]$ by a subdivision into boxes. On a box with centre $c$, $M(c+\Delta)=M(c)+J(c)\Delta+R$, with $J$ the gradient at $c$ and $R$ the second-order remainder. $R$ is enclosed by interval bounds on all second derivatives over the box, from forward-mode differentiation in interval arithmetic. The affine part takes its values in the convex hull of its values at the four corners, and the positive definite matrices form a convex cone. It therefore suffices that each of the four corner matrices, plus the enclosure of $R$, is positive definite. This is checked by an interval Cholesky factorization: positive pivots certify every symmetric matrix in the interval matrix. Boxes that fail are bisected along the longer side. For $\tau\in[10^7,\infty]$, a single interval in $\tau$ suffices ($\rho_a\le10^{-7}$), with $[0,1/32]$ split into $16$ parts. All arithmetic is IEEE~754 double precision, where $+,-,\times,\div$ and $\sqrt{\ }$ are correctly rounded, and every result is widened outward by one unit in the last place. No other library functions are used. The check covers $1{,}533{,}962$ boxes and $16$ tail boxes for $S=\{1,4\}$, and $1{,}604{,}036$ boxes and $64$ tail boxes for $S=\{1,4,16\}$. This proves Theorem~\ref{thm:unkN}.

\textbf{Consistency.} Taken as standard are the correct rounding of the IEEE~754 operations, together with outward rounding by one unit in the last place, and the interval Cholesky criterion for positive definiteness. As a check with independent code, inserting $Y_t=F(t\,s)$ into the conditions of Theorem~\ref{thm:unk}, built from the reduced maps at fixed $N$, gives smallest eigenvalues (divided by $s$) of about $9\cdot10^{-5}$ at $N=1024$ and $4096$ and $7.9\cdot10^{-5}$ at $N=65536$, over $t<60\sqrt N$. The bound $0.691832$ lies below the fixed-$N$ bounds $0.703432$ ($N=1024$) and $0.701678$ ($N=4096$) of Theorem~\ref{thm:unk}. The entries of $F$ are bounded by $20$ ($S=\{1,4\}$) and $30$ ($S=\{1,4,16\}$) in absolute value on a grid in $\tau$, and the fit keeps a margin of $10^{-3}$ in every condition on its fitting grid. Potentials of this form with larger entries reach slightly higher values numerically (about $0.6935$ with entries up to $50$).

The reduced maps agree with the unreduced matrices for $N=6,7,8$, and for a single count the program reproduces the optima of Table~\ref{tab:opt}. At $N=6$ and $S=\{1,2\}$, the unreduced program over all $21$ inputs, with the worst case over inputs and no symmetry assumed, stopped after $4$ calls, has optimum $0.9618$; the certificate from the reduced program gives $0.961773$.

\subsection{Numerical observations}

The following values are solutions of the reduced program in double precision and are not certified.
\begin{itemize}
\item For $S=\{1,4\}$ the optimum is $0.7280$, $0.7078$, $0.7035$ and $0.7020$ at $N=64$, $256$, $1024$ and $4096$. The differences shrink by a factor of about $3$ per step, which points to a limit near $0.700$, a ratio of about $1.089$ to the known-count constant.
\item The cost grows with the width of $S$: at $N=1024$ the bound is $3.6\%$ above the known-count constant for $\{1,2\}$, $9.5\%$ for $\{1,4\}$, $14\%$ for $\{1,9\}$ and $\{1,16\}$, and $18\%$ for $\{1,4,16\}$; at $N=4096$ it is $25\%$ for $\{1,4,16,64\}$. Adding the middle count, $S=\{1,2,4\}$, gives the same value as $\{1,4\}$ up to solver accuracy ($0.7037$ against $0.7035$ at $N=1024$).
\item The limit $N\to\infty$ of the program can be written directly: at $s=0$ the rescaled conditions of Theorem~\ref{thm:unkN} have constant coefficients, and discretizing $F$ on a grid in $\tau$ (midpoint rule, entries bounded by $50$) gives $0.6413$ for $S=\{1\}$ (the exact value is $0.6427$), $0.6993$ for $\{1,4\}$, $0.752$ for $\{1,4,16\}$ and $0.787$ for $\{1,4,16,64\}$.
\end{itemize}

\section{Scope and formal verification}\label{sec:lean}

\textbf{Known count.}
\begin{itemize}
\item The lower bound covers every algorithm in the setting of Section~\ref{sec:model}, with intermediate measurements, classical control and any workspace, and every $N$, $m$ and $k$. Theorem~\ref{thm:lb} holds at every finite $N$. The constant $1/2+1/\pi$ in Corollary~\ref{cor:k} and Proposition~\ref{prop:ub} is asymptotic in $N$ for fixed $m$ and $k$.
\item Lean~4 with Mathlib (folder \path{laif/zero-error-search-constant/lean} of the repository \url{https://github.com/ssenge/LAIF}; Lean v4.36.0-rc1, Mathlib at revision \texttt{d875a8de5222f62cf1c2fafc7984588adadc990a}) checks, with only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound} (14 declarations in the axiom report), Lemma~\ref{lem:round} for every finite family of vectors in a real inner product space and every family of orthogonal projections with $\sum_y\|\Pi_yv\|^2\le m\|v\|^2$ (\texttt{angle\_step}, both directions in \texttt{angle\_step\_abs}). Complex states are covered by viewing the complex space as a real one, with the real part of the inner product. Lean also checks the halting condition on both branches (\texttt{halting\_left}, \texttt{halting\_right}), Lemma~\ref{lem:pot} (\texttt{round\_step}, \texttt{halting\_mono}, \texttt{halting\_mono'}), with the Lipschitz property of $h$ (\texttt{hfun\_lip}) and the tangent-line inequalities (\texttt{tangent\_ineq}, \texttt{cot\_tangent}), and the telescoping step (\texttt{lower\_bound}): every trajectory of states $(a_t,b_t)$ from $a=b=1$ to $a_T=0$, whose rounds move $\omega$ by at most $\delta$ and whose halting steps lower $a$ and keep the state feasible, has $\pi/4+1/2-\theta\le\delta\sum_ta_t$.
\item On paper only: the normal form of an algorithm as such a trajectory (relabelling, the real off-diagonal $b$, the identity $\|\bar\psi\|^2=(a+(N-1)b)/N$), the limit $T\to\infty$ for algorithms without a bound on the number of rounds, Corollary~\ref{cor:k} and Proposition~\ref{prop:ub}.
\item Non-vacuity in Lean: a one-dimensional family with $N=4$ and $m=1$ attains the bound of Lemma~\ref{lem:round} exactly (the angle moves from $0$ to $\pi/3=2\arcsin(1/2)$; \texttt{tightP\_hyp}), and exact Grover search at $N=4$ is a trajectory that satisfies every hypothesis of \texttt{lower\_bound}, whose conclusion has $\pi/4+1/2-\theta>0$ (\texttt{cc\_pos}, \texttt{theta\_four}).
\item The optima in Table~\ref{tab:opt} come from a semidefinite program in double precision. Lemmas~\ref{lem:round} and~\ref{lem:pot} are also checked numerically: on random instances, through the exact one-round program, on fine grids for $N$ up to $10^6$, and along the optimal trajectories.
\end{itemize}

\textbf{Unknown count.}
\begin{itemize}
\item Theorem~\ref{thm:unk} holds at the listed values of $N$ and $S$. Theorem~\ref{thm:unkN} holds for $S=\{1,4\}$ and $S=\{1,4,16\}$ and every $N\ge1024$, so the constants are at least $0.691832$ and $0.742126$ also in the limit $N\to\infty$. For $N<1024$, $S=\{1,4\}$ is covered only at $N=64$ and $256$, by Theorem~\ref{thm:unk}. Other sets $S$ are covered only at the listed $N$ of Theorem~\ref{thm:unk}, and sets $S$ of unbounded width are not covered; the numerical observations above suggest how the constant behaves there.
\item The program and its derivation (normal form, symmetrization, Schur-Weyl blocks, Clebsch-Gordan maps) are proved on paper.
\item The bounds are computer-assisted. Theorem~\ref{thm:unk} uses rational certificates checked in exact arithmetic, with $60$-digit outward-rounded interval arithmetic for the square roots of the Clebsch-Gordan coefficients. Theorem~\ref{thm:unkN} uses outward-rounded double-precision interval arithmetic over boxes in $(\tau,s)$; the rescaling, the continuity of the conditions and the infinite-horizon limit are proved on paper. There is no Lean formalization of the unknown-count results.
\item The known-count column of Table~\ref{tab:unk} and the numerical observations come from a semidefinite program in double precision, with values accurate to about $10^{-3}$ for the runs that the solver reports as optimal. The comparison with a known count also uses the converse direction: every feasible point of the single-count program is realized by an algorithm, since Gram matrices of states with the halting and zero-error conditions determine the states up to an $x$-independent isometry. The gap between the certified bounds and that column is at least $0.059$, far above the solver accuracy.
\end{itemize}

\textbf{Scripts.} The repository folders \path{laif/zero-error-search-constant} and \path{laif/unknown-count-search-constant} contain the programs: \path{sim/bss.py} (the program of Table~\ref{tab:opt}), \path{sim/parallel.py} (the exact one-round program for $m$ parallel queries), \path{sim/check_lb.py} (asserts for Lemmas~\ref{lem:round} and~\ref{lem:pot}); \path{sim/multiw.py} (the reduced program), \path{sim/cert63.py} and the stored certificates \path{sim/cert_N*_S*.json} (Theorem~\ref{thm:unk}), \path{sim/unif63.py}, \path{sim/unifv63.py}, \path{sim/iv63.py} and \path{sim/ucert_S*_Nge1024.json} (Theorem~\ref{thm:unkN}).

\section*{Use of AI}

The results, the proofs, the programs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and the checking rules, reviewed the claims and is responsible for the content. The Lean files and scripts that check parts of the results are in the repository named in the paper.

\end{document}